\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Weighted affine radial null focusing from three calibrated scalar-wave traces},pdfauthor={Lin Tao},pdfsubject={Sharp deterministic recovery on bare C2 metrics}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\norm}[1]{\left\|#1\right\|_\infty}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\R}{\mathbb R}
\newcommand{\Ptwo}{\mathcal P_2}
\newcommand{\D}{\mathcal D}

\title{Weighted affine radial null focusing from three calibrated scalar-wave traces\\[4pt]\large Sharp deterministic recovery on a bare $C^2$ metric prior}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: 0009-0004-1291-515X}
\date{27 December 2026\\[2pt]\small QCSR-C05, Revision 1}
\begin{document}
\maketitle
\begin{abstract}
We consider a static spherical shell with two unknown positive $C^2$ metric functions and a shared bounded continuous scalar nuisance. The data are three actual continuous causal ramp traces of minimally coupled scalar waves, with two mass-squared values separated by $\Delta>0$ and one angular contrast. For a fixed nonnegative smooth optical-position weight compactly supported in the free interior, we prove that the signed integral of radial null Ricci curvature against the affinely normalized null measure has deterministic minimax absolute error comparable to $\min\{1,\sqrt{\delta/\Delta}\}$, where $\delta$ is the absolute trace error. The upper bound holds over the full capped prior, without a modulus of continuity of the metric second derivatives or the nuisance. The lower bound assumes positive near-flat slack and uses exact compensation of the reference and angular channels, with a fixed-width oscillatory conformal perturbation: the remaining complete trace differs by $O(\Delta h^4)$ while the averaged focusing separates at order $h^2$ with a negative explicit coefficient. A full nonlinear signed double-primitive ramp estimate, including the product scattering tail, controls both constructions. At any fixed interior sphere the same calibrated null-Ricci component instead has a positive noise-independent minimax lower bound for every $\delta>0$, despite exact recovery at zero noise. The result concerns a fixed optical weight, not a common affine-coordinate weight, and makes no energy-condition or dynamical gravitational claim.
\end{abstract}

\section{Introduction}
Does stable recovery of geometry from waves imply stable recovery of the curvature governing the focusing of radial null rays? On a bare two-jet cap it need not: small metric variations can have second derivatives of order one. The more operational question is whether a fixed weighted average of the same curvature is stable, and at which noise scale.

The classical geometric ingredients are the null Raychaudhuri equation and spherical warped-product curvature \cite{raychaudhuri,sachs,dobarro,poisson}. They provide an exact identity, not an inverse stability theorem. In the restricted calibrated static model studied here, the affine scale is determined by the inner static clock, while the optical coordinate is determined by the radial light travel time. We fix a weight in this latter coordinate and estimate its signed affine null-Ricci integral. The distinction is important because the map from optical position to affine parameter depends on the unknown lapse.

The continuous-wave inverse input is the signed-primitive lemma of the companion work \cite{rev3}, reproduced in full in Section~\ref{sec:kernel} to keep this paper self-contained. The new result is not a claim about the number of channels, finite time tags, or pointwise scalar curvature. Instead it combines a first-variation estimate in the \emph{zeroth} metric jets with a fixed-width compensated oscillation whose quadratic averaged contribution survives cancellation of its first-order weighted response. The result is a sharp order of deterministic information loss for a distinct geometric functional.

\section{Calibrated shell and physical channels}
\subsection{Prior and experiment}
Fix $R,L>0$ and write $r_0(x)=R+x$. On $[0,L]$ use
\begin{equation}\label{metric}
 g=A(x)^2(-\dd t^2+\dd x^2)+r(x)^2\dd\Omega^2 .
\end{equation}
Here $A,r$ are positive $C^2$ functions. The prior has fixed positive lower bounds $A_{\min},r_{\min}$ and finite $C^2$ caps, including $A\le A_{\max}$ and $|r''|\le R_2$. Both functions agree with $1,r_0$ on two fixed collars $[0,l_-]$ and $[L-l_+,L]$, with $l_-,l_+>0$ and $l_-+l_+<L$. The free interior contains an open interval. No common modulus of continuity of the metric second derivatives and no H\"older cap are imposed. A single real function $V\in C[0,L]$ obeys $\norm V\le V_{\max}$ and $\mu_0+V>0$; no derivative cap or common modulus of continuity is imposed on $V$.

The allowed masses squared are $\mu_0>0$ and $\mu_0+\Delta$ with $0<\Delta\le\Delta_0$, where $\mu_0,\Delta_0$ are fixed. A channel consists of one such mass and one spherical harmonic of integer degree $\ell\ge0$; the magnetic index is immaterial for the radial equation. We use the same fixed ramp in each channel. The prior is fixed independently of $\Delta$ and noise. For the lower bounds we assume genuine slack: there are $\rho_g,\rho_V>0$ such that collar-preserving geometries with
\[
 \|A-1\|_{C^2}+\|r-r_0\|_{C^2}\le\rho_g,
 \qquad \norm V\le\rho_V,\qquad \mu_0+V\ge\mu_0/2
\]
are admissible (with positive geometry). The constants may be decreased to ensure all original caps. This is a nondegenerate near-flat prior; it does not require all allowed geometries to be perturbations of arbitrarily small size. A zero-slack prior that fixes a coefficient or forbids compensation is not covered by the lower bounds. Upper bounds and exact identification require only the stated caps and positivity.

The inner sphere fixes the areal radius $R$ and the proper static clock $t$. Radial null rays have slopes $\dd t=\pm\dd x$; the optical coordinate is measured from the inner sphere. Thus the comparison is in a fixed physical gauge with no free radial translation or clock rescaling. We use zero past and no incoming waves. Extend the metric flat beyond the outer collar and $V$ continuously and boundedly past $L$; the causal result below shows that continuation does not affect the observation. For our lower examples one can use the same flat exterior and zero exterior nuisance.

\subsection{Minimal Klein--Gordon reduction}
With signature $(-+++)$ and $\Box_g=|g|^{-1/2}\partial_a(|g|^{1/2}g^{ab}\partial_b)$, the equation is
\[
 (\Box_g-\mu-V)\Phi=0.
\]
The density is $A^2r^2\sin\vartheta$. Substitution into the divergence yields
\[
 A^2\Box_g\Phi=-\Phi_{tt}+r^{-2}\partial_x(r^2\partial_x\Phi)
                      +(A^2/r^2)\Delta_{S^2}\Phi .
\]
Take a normalized real harmonic $Y$ with $\int_{S^2}|Y|^2\dd\Omega=1$ and
$-\Delta_{S^2}Y=\lambda_\ell Y$, $\lambda_\ell=\ell(\ell+1)$.
Complex harmonics give the same formula with conjugate projection. Substituting $\Phi=w(t,x)Y/r(x)$ gives
$r^2(w/r)_x=rw_x-r'w$ and its derivative $rw_{xx}-r''w$. Thus the exact reduced equation is
\begin{equation}\label{q}
 w_{tt}-w_{xx}+q_{\mu\ell}w=0,
 \qquad q_{\mu\ell}=r''/r+A^2(\mu+V)+\lambda_\ell A^2/r^2 .
\end{equation}
No conformal coupling is assumed. There is no $A'$ term from the two-dimensional conformal base; $r''/r$ must be retained. For the triple of interest $(\mu_0,0),(\mu_0+\Delta,0),(\mu_0,1)$ a common sup cap is
\begin{equation}\label{Q}
 Q=R_2/r_{\min}+A_{\max}^2(\mu_0+\Delta_0+V_{\max}+2/r_{\min}^2).
\end{equation}
It is independent of the mass gap. Any other fixed angular channel has its own finite cap. There is in general no uniform reduced-potential derivative bound.

\subsection{Physical normalization and finite energy}
Prescribe $\Phi(0,t,\omega)=f(t)Y(\omega)/R$, where $f=0$ for $t<0$, $f(t)=t$ for $0\le t\le2L$, and a fixed smooth later taper makes $f$ compactly supported in $H^1(\R)$. The known derivative jumps at zero, but the drive itself is continuous and is not an impulse. The reduced boundary datum is $w(0,t)=f(t)$.

Let $n=A^{-1}\partial_x$ be the positive-$x$ unit normal and
$M(t)=\int_{S^2}\overline Y\partial_n\Phi(0,t,\omega)\dd\Omega$. Since $A(0)=1$, $r(0)=R$, $r'(0)=1$, the calibrated observation is
\begin{equation}\label{read}
 w_x(0,t)=RM(t)+f(t)/R,\qquad F(q)(t)=w_x(0,t)+f'(t).
\end{equation}
An area integral has a further known factor $R^2$; using the opposite normal changes a known sign. The direct front is $-f'$; remove it using the known input, not a derivative of noisy output. The residual has continuous right value zero at $t=0$. The finite-energy solution and this claim are verified in Section~\ref{sec:kernel}. In particular $\delta$ denotes absolute error in the calibrated continuous record, equivalent to the physical projection error up to fixed factors.

\subsection{Data, geometric target and main result}
Write $b=A^2$, $c=b/r^2$, and $I=(l_-,L-l_+)$. The three selected rows $(\mu_0,0),(\mu_0+\Delta,0),(\mu_0,1)$ are denoted by $0,M,J$. The scalar $w(t,x)$ in the wave equation is a radial amplitude; below $w(x)$, without a time argument, is a fixed spatial weight unrelated to the drive. The observed functions are
\begin{equation}\label{data}
 Y_i=F(q_i)+e_i,\qquad \max_{i=0,M,J}\norm{e_i}\le\delta,
 \qquad 0\le t\le 2L .
\end{equation}
Errors are arbitrary bounded functions and need not coincide between channels or worlds. The nuisance is common to the three channels within each world but may differ between worlds. No derivative of noisy output is supplied. All trace norms run over $[0,2L]$, and spatial norms over $[0,L]$ unless indicated.

Fix once and for all $w\in C_c^\infty(I)$, $w\ge0$, $w\not\equiv0$. Use signature $(-+++)$ and the Riemann sign for which the unit sphere has scalar curvature $+2$. Let $k$ be the future outgoing radial affine tangent with Killing energy $-g(\partial_t,k)=1$, specified by the inner collar. The target is
\begin{equation}\label{target}
 \mathcal J_w(g)=\int_{\lambda(0)}^{\lambda(L)}
 w(x(\lambda))\operatorname{Ric}_g(k,k)\dd\lambda .
\end{equation}
The same calibrated optical weight is used in every world; the affine coordinate itself is metric dependent. Static spherical symmetry removes launch-time and angular dependence. Define the deterministic minimax risk
\[
 \mathcal R_w(\delta,\Delta)=\inf_T\sup_{g,V,e}
 |T(Y_0,Y_M,Y_J)-\mathcal J_w(g)| .
\]
The infimum is over deterministic scalar estimators, with no computation or measurability restriction. For a designated $x_*\in I$, define $\mathcal R_{x_*}^{\rm pt}$ analogously with target $\operatorname{Ric}_g(k,k)(x_*)$.

\begin{theorem}[Sharp weighted focusing versus pointwise instability]\label{main}
Under the frozen bare $C^2$ prior, the upper bound below holds without slack, and with the positive slack of Section 2 there are constants $0<a_w\le A_w<\infty$ such that
\begin{equation}\label{risk}
 a_w\min\{1,\sqrt{\delta/\Delta}\}
 \le \mathcal R_w(\delta,\Delta)
 \le A_w\min\{1,\sqrt{\delta/\Delta}\},\qquad
 \delta\ge0,\quad 0<\Delta\le\Delta_0 .
\end{equation}
For each designated $x_*\in I$, under the same slack there are fixed positive constants $a_{x_*},A_{x_*}$ with
\[
 a_{x_*}\le\mathcal R_{x_*}^{\rm pt}(\delta,\Delta)
 \le A_{x_*}\quad (\delta>0,\ 0<\Delta\le\Delta_0).
\]
Both risks vanish at $\delta=0$. Constants depend on the fixed prior scales, on the weight or designated sphere as appropriate, and for lower bounds on slack, but not on $\delta,\Delta$. The saturation scale is expressed in fixed calibrated units. No uniformity over shrinking weights is asserted.
\end{theorem}

\section{Affine normalization and the full Ricci tensor}\label{sec:geometry}
Put $u=\tfrac12\log b$ and let $B=b(-\dd t^2+\dd x^2)$ be the Lorentzian base. Its nonzero Christoffel symbols are
\[
 \Gamma^t_{tx}=\Gamma^t_{xt}=\Gamma^x_{tt}=\Gamma^x_{xx}=u'.
\]
For $l=\partial_t+\partial_x$, $\nabla_l l=2u'l$; a radial base-tangent curve has no angular acceleration. Thus
\begin{equation}\label{affine}
 k=b^{-1}l,\qquad \nabla_k k=0,\quad g(k,k)=0,\quad
 -g(\partial_t,k)=1,\qquad \dd\lambda=b\dd x .
\end{equation}
Indeed $l(b^{-1})=-b'/b^2$, which cancels the connection acceleration. The Killing energy is fixed everywhere, not adjusted to each data set.

For completeness denote the unit sphere metric by $\gamma_{AB}$. The mixed connection symbols are $\Gamma^a_{AB}=-r\partial^a r\,\gamma_{AB}$ and $\Gamma^A_{aB}=r^{-1}(\partial_a r)\delta^A_B$, in addition to the base and sphere connections. Substitution in the Ricci tensor gives the warped-product formulas (cf. \cite[Prop.~2.5]{dobarro})
\[
 \operatorname{Ric}_{ab}=\operatorname{Ric}_{B,ab}
 -2r^{-1}\operatorname{Hess}_B(r)_{ab},\quad
 \operatorname{Ric}_{aA}=0,
 \quad
 \operatorname{Ric}_{AB}=(1-r\Box_Br-|\nabla_Br|^2)\gamma_{AB}.
\]
Here $\operatorname{Ric}_{B,tt}=u''$, $\operatorname{Ric}_{B,xx}=-u''$ and the Hessian entries are $-u'r'$, $r''-u'r'$ respectively, with mixed entry zero. The complete nonzero blocks are therefore
\begin{align}
 \operatorname{Ric}_{tt}&=u''+2u'r'/r,\
 \operatorname{Ric}_{xx}&=-u''-2(r''-u'r')/r,\
 \operatorname{Ric}_{AB}&=\left(1-\frac{rr''+(r')^2}{b}\right)\gamma_{AB}.
\end{align}
All off-block entries and $\operatorname{Ric}_{tx}$ vanish. In particular the physical null contraction is
\begin{equation}\label{ric}
 \operatorname{Ric}_g(k,k)=-\frac{2}{rb^2}(r''-b'r'/b)
 =-\frac{2}{rb}(r'/b)' .
\end{equation}
This is not the Ricci contraction with the nonaffine $l$. The base Ricci cancels because the base is two-dimensional and $k$ null. Independently, the area $4\pi r^2$ gives expansion $\theta=2\dot r/r$ with affine derivative denoted by a dot. The spherical radial congruence has zero shear and twist, so null Raychaudhuri gives $\dot\theta+\theta^2/2=-\operatorname{Ric}(k,k)$ and hence $-2\ddot r/r$, agreeing with \eqref{ric} since $\ddot r=b^{-1}(r'/b)'$. No field equation or energy inequality is involved.

Multiplying by the affine measure and integrating by parts yields
\begin{equation}\label{J}
 \mathcal J_w=-2\int_0^L\frac{w}{r}(r'/b)'\dd x
 =2\int_0^L (w/r)'\frac{r'}{b}\dd x .
\end{equation}
The boundary term $-2[wr'/(rb)]_0^L$ vanishes by compact support. This first-order representation is the starting point for stability, but bounding it naively in $r'$ would lose regularity.

\section{Causal ramp lemma for a sup-bounded continuous potential}\label{sec:kernel}
For a continuous function $h$ on the shell put
\[
 (\Ptwo h)(y)=\int_0^y(y-x)h(x)\dd x .
\]
This is a signed primitive, not the primitive of $|h|$.
\begin{lemma}[Two-potential equivalence]\label{lem:primitive}
For any real $p,q\in C[0,L]$ with $\norm p,\norm q\le Q$, the causal ramp reads satisfy
\begin{equation}\label{primitive}
 c_R\norm{\Ptwo(q-p)}\le\norm{F(q)-F(p)}\le C_R\norm{\Ptwo(q-p)} ,
\end{equation}
where $0<c_R\le C_R<\infty$ depend only on $Q,L$. In particular, equality of exact ramp traces implies equality of potentials on the closed shell. No smallness or derivative premise is needed.
\end{lemma}
We develop the proof in full, treating the closed-triangle edges and the rough-potential limit explicitly.

\subsection{Goursat construction and \texorpdfstring{$C^1$}{C1} control}
For proof only introduce a causal impulse kernel
\[
 G_q(x,t)=\delta_0(t-x)+\mathbf 1_{t\ge x} B_q(x,t),
\]
where $\delta_0$ is the temporal Dirac distribution. Behind the front require $B_{tt}-B_{xx}+qB=0$ and $B(0,t)=0$. The derivative-of-Dirac terms from the front cancel in the wave operator, leaving the coefficient $q(x)+2(B_t+B_x)(x,x)$ at the front. Therefore the required datum is $B(x,x)=-\frac12\int_0^x q(z)\dd z$. With $u=(t+x)/2$, $v=(t-x)/2$ set
\[
 K(u,v)=B(u-v,u+v),\qquad a(u)=-\tfrac12\int_0^u q(z)\dd z .
\]
As $\partial_t^2-\partial_x^2=\partial_u\partial_v$, the equation and boundaries become
\[
 K_{uv}=-q(u-v)K,\qquad K(u,0)=a(u),\qquad K(v,v)=0.
\]
Integrating $K_{uv}$ over $[v,u]\times[0,v]$ gives exactly
\begin{equation}\label{goursat}
 K(u,v)=a(u)-a(v)-\int_v^u\int_0^v q(\alpha-\beta)K(\alpha,\beta)\dd\beta\dd\alpha .
\end{equation}
The measured triangle is $0\le v\le u\le L$. For the $j$th power of the integral operator, enlarge the ordered integration domains separately in $\alpha$ and $\beta$ to the two simplices of side $L$. Each nested coordinate decreases, so its operator sup norm is at most $Q^jL^{2j}/(j!)^2$. The Neumann series is uniformly convergent, and iteration of the homogeneous equation proves uniqueness. For example set
\begin{equation}\label{N}
 N_0=QL e^{QL^2},\qquad N_1=Q/2+2QLN_0.
\end{equation}
Then $|K|\le N_0$. Differentiating only the moving limits in \eqref{goursat} gives
\begin{align}
 K_u&=-q(u)/2-\int_0^v q(u-\beta)K(u,\beta)\dd\beta,\label{Ku}\\
 K_v&=q(v)/2+\int_0^v q(v-\beta)K(v,\beta)\dd\beta
                -\int_v^u q(\alpha-v)K(\alpha,v)\dd\alpha.\label{Kv}
\end{align}
The first partials are continuous on the closed triangle, one-sided at edges, and both bounded by $N_1$. The mixed derivative is directly $-q(u-v)K$. The construction works on any bounded extended triangle. Subtract \eqref{goursat} for two potentials and apply the same bounded inverse: the forcing difference is at most $(L+L^2N_0)\norm{q-p}$. Subtracting \eqref{Ku}--\eqref{Kv} then bounds the first partial differences by a constant times $\norm{q-p}$. In particular uniform smooth approximations imply uniform closed-triangle $C^1$ convergence.

The actual solution is the time convolution $w=G_q*f$:
\begin{equation}\label{sol}
 w(x,t)=f(t-x)+\int_x^t B_q(x,\tau)f(t-\tau)\dd\tau\quad(t\ge x),
\end{equation}
and zero for $t<x$. The distributional equation follows from the front relation and characteristic equation (or by the uniform smooth approximation just established). The boundary is $f$. Uniqueness follows by applying the energy
$\frac12\int(|w_t|^2+|w_x|^2+\kappa |w|^2)\dd x$ with $\kappa>0$ to the homogeneous-boundary difference: its time derivative is $\int (\kappa-q)ww_t\dd x$, bounded by a fixed constant times the energy. The boundary flux vanishes and Gronwall gives zero from the zero initial state. This argument can be applied on causal domains or to the zero-past finite-support solutions on the extended half-line; finite propagation and the no-incoming condition exclude an extra exterior signal. The computation holds for energy solutions by approximation. Formula \eqref{sol} has first weak derivatives locally square-integrable: $f(t-x)$ has that property and the tail and its first derivatives are bounded on finite triangles. Its support at fixed nonnegative time lies in $[0,t]$. Division by positive $r$ and the fixed smooth harmonic preserve finite physical energy (including angular gradient and mass terms, with bounded local metric weights). Thus this is a finite-energy drive although the auxiliary kernel is distributional.

At the boundary, differentiating \eqref{sol} includes the lower-limit term $-B_q(0,0)f(t)=0$. Hence on the measured interval
\begin{equation}\label{Ftail}
 F(q)(t)=\int_0^t B_{q,x}(0,\tau)(t-\tau)\dd\tau ,
\end{equation}
which is continuous and has value zero at the origin.

\subsection{Nonlinear convolution Wronskian and exact tail averages}
First let $p,q$ be smooth. Define a causal time-convolution Wronskian
\[
 W=(\partial_xG_q)*G_p-G_q*(\partial_xG_p).
\]
Convolution, not pointwise multiplication of distributions, is intended; all temporal convolution variables on a bounded interval are restricted by the causal supports. Spatial mixed terms cancel, and using $G_{xx}=G_{tt}+qG$ yields
\[
 W_x=(q-p)G_q*G_p .
\]
The second time derivatives cancel because they commute with convolution. At $x=0$ both kernels are $\delta_0(t)$, so $W(0)*f=F(q)-F(p)$. At any terminal $X>L$ all terms of $W(X)*f$ are supported in $t\ge2X$. Integrate in $x$ to $X$ and convolve with the actual ramp. For $h=q-p$ and $0\le y\le L$ the exact result is
\begin{equation}\label{W}
 D(y):=F(q)(2y)-F(p)(2y)=-\int_0^y h(x)[2(y-x)+E(y,x)]\dd x.
\end{equation}
The minus sign is from the zero terminal contribution, which vanishes in a neighborhood of the entire observation interval. No endpoint half-weight enters: the ramp is continuous at zero and the integrand vanishes at $x=y$.

Write $d=y-x$, $s=2d$ and
$T_j(\theta)=K_j(x+d\theta,d\theta)$ for $j=q,p$. The delta--delta term of the double kernel convolved with $f$ is $s$. The two delta--tail terms are
\[
 \int_0^s(s-z)[B_q(x,x+z)+B_p(x,x+z)]\dd z .
\]
The tail--tail term is the integral of $(s-z-z')B_q(x,x+z)B_p(x,x+z')$ over $z,z'\ge0$, $z+z'\le s$.
Scaling the integration variables by $s$ gives the exact formulas
\begin{align}
 E(y,x)&=s^2U+s^3Z,\label{E}\\
 U&=\int_0^1(1-\theta)[T_q(\theta)+T_p(\theta)]\dd\theta,\label{U}\\
 Z&=\int_0^1\int_0^{1-\eta}(1-\theta-\eta)
 T_q(\theta)T_p(\eta)\dd\theta\dd\eta .\label{Z}
\end{align}
The ramp factor and the Jacobians produce precisely these powers. All arguments have $u\le y\le L$; there is no dependency on the continuation beyond the shell. The full nonlinear product term is indispensable. Uniform convergence from \eqref{goursat}--\eqref{Kv} and \eqref{Ftail} also gives \eqref{W} for continuous potentials.

\subsection{Eliminating uncontrolled potential derivatives}\label{sec:average}
The key issue is not a bound on the unaveraged $K_{uu}$ or $K_{vv}$: indeed $K_{uu}(u,0)=-q'(u)/2$ for smooth $q$. Oscillatory smooth potentials in a sup ball disprove such a uniform bound. We instead estimate $E_{xx}$, at fixed $y$, before taking a rough limit.

Temporarily take smooth $q$, suppress its subscript, and put $S=K_u+K_v$. Differentiate \eqref{Ku} in $u$ and \eqref{Kv} in $v$. Integrate derivative terms in the integration variables, using $q'(u-\beta)=-\partial_\beta q(u-\beta)$ and $q'(\alpha-v)=\partial_\alpha q(\alpha-v)$. One finds
\begin{align}
 K_{uu}&=-q'(u)/2+R_u, & K_{vv}&=q'(v)/2+R_v,\label{pure}\\
 R_u&=[q(u-\beta)K(u,\beta)]_0^v
     -\int_0^v q(u-\beta)S(u,\beta)\dd\beta,\label{Ru}\\
 R_v&=2q(0)K(v,v)-[q(v-\beta)K(v,\beta)]_0^v \notag\\
 &\quad+\int_0^v q(v-\beta)S(v,\beta)\dd\beta
       +[q(\alpha-v)K(\alpha,v)]_v^u \notag\\
 &\quad-\int_v^u q(\alpha-v)S(\alpha,v)\dd\alpha.\label{Rv}
\end{align}
In detail the derivative of the negative integral in \eqref{Ku} gives $-\int(q'K+qK_u)$: the $q'$ integration produces the positive endpoint bracket and the negative $K_v$ integral. The positive integral of \eqref{Kv} has moving upper limit contributing $q(0)K(v,v)$, followed by $\int(q'K+qK_u)$; integration produces the negative bracket and positive $K_v$ term. The negative integral of \eqref{Kv} has moving lower limit contributing another $q(0)K(v,v)$ followed by $\int(q'K-qK_v)$, giving the positive bracket and negative $K_u$ term. The two displayed moving terms vanish by the diagonal datum, not by assuming $q(0)=0$. At $u=v$ the pure derivatives sum to zero, consistent with $K(v,v)=0$ and $K_{uv}(v,v)=0$.

The remainders have no potential derivatives. Conservative bounds are
\[
 |R_u|,|R_v|\le N_2:=6QN_0+4QLN_1,\qquad |K_{uv}|\le QN_0 .
\]
All these remainders are continuous and vary Lipschitz-continuously in the uniform potential topology by the first-partial bounds and difference estimates.

At fixed $y$, the domain in \eqref{U}--\eqref{Z} is fixed, and the $x$ derivative of $T_j$ is
$\D_\theta=(1-\theta)\partial_u-\theta\partial_v$ acting on $K_j$ at its arguments. The coefficients of this operator are independent of $x$. Thus
\begin{align}
 T_{j,xx}&=-\tfrac12(1-\theta)^2q_j'(x+d\theta)
             +\tfrac12\theta^2 q_j'(d\theta)+\mathcal R_j,\label{Txx}\\
 \mathcal R_j&=(1-\theta)^2R_u-2\theta(1-\theta)K_{uv}+\theta^2R_v ,
\end{align}
where $q_j$ is $q$ or $p$. In particular
$|T_j|\le N_0$, $|T_{j,x}|\le N_1$ and
$|\mathcal R_j|\le N_3:=N_2+2QN_0$.

For $d>0$ and any polynomial weight $P$ the exact angle integration is
\begin{equation}\label{angle}
 \int_0^b P(\theta)q_j'(c+d\theta)\dd\theta
 =\frac{[P(\theta)q_j(c+d\theta)]_0^b
          -\int_0^b P'(\theta)q_j(c+d\theta)\dd\theta}{d}.
\end{equation}
For the single-tail term use $b=1$ and either $(c,P)=(x,(1-\theta)^3)$ or $(0,(1-\theta)\theta^2)$. The first has a nonzero lower endpoint $-q_j(x)$; the second vanishes at both ends. The weights have sup at most one and derivatives at most three, giving a bound $5Q/d$ on each right-hand side.

For the product-tail term, differentiate both factors:
\begin{align}
 Z_{xx}=\int_0^1\int_0^{1-\eta}(1-\theta-\eta)
 \big[&T_{q,xx}(\theta)T_p(\eta)
 +2T_{q,x}(\theta)T_{p,x}(\eta)\notag\\
 &+T_q(\theta)T_{p,xx}(\eta)\big]\dd\theta\dd\eta.\label{Zxx}
\end{align}
In the first term hold $\eta$ fixed and apply \eqref{angle} with $b=1-\eta$ and weights $(1-\theta-\eta)(1-\theta)^2$ or $(1-\theta-\eta)\theta^2$. The factor $T_p(\eta)$ is independent of $\theta$, so its derivatives are not introduced by angle integration. In the last term exchange $q,\theta$ with $p,\eta$. The cross term already uses only first partials. These weights vanish on the slanted side of the simplex, while the lower-axis weights are respectively $1-\eta$ and zero; all boundary evaluations are included. The slice at $\eta=1$ has zero integral and zero bracket. The weights and their derivatives satisfy the same uniform bounds irrespective of slice length, so no divergence at the corner or hidden moving-domain term appears.

From \eqref{U}--\eqref{Zxx}, one can use
\begin{align}
 |U|&\le N_0, & |U_x|&\le N_1,
 & |U_{xx}|&\le 2N_3+10Q/d,\label{boundU}\\
 |Z|&\le N_0^2/6, & |Z_x|&\le 2N_0N_1/6,\notag\\[-3pt]
 |Z_{xx}|&\le 2N_0N_3+2N_1^2+10QN_0/d.\label{boundZ}
\end{align}
These intentionally loose estimates are not uniform bounds on $U_{xx},Z_{xx}$ at $d=0$. In the full kernel, $s_x=-2$ gives
\begin{equation}\label{Exx}
 E_{xx}=8U-8sU_x+s^2U_{xx}+24sZ-12s^2Z_x+s^3Z_{xx}.
\end{equation}
The potentially singular powers cancel, since $s^2/d=4d$ and $s^3/d=8d^2$. Inserting the preceding estimates gives, for example,
\begin{align}
 M_*={}&8N_0+16LN_1+8L^2N_3+40QL+8LN_0^2
       +16L^2N_0N_1\notag\\
      &+8L^3(2N_0N_3+2N_1^2)+80QL^2N_0,\label{M}\\
 |E_{xx}|&\le M_* .\notag
\end{align}
The diagonal data $E(y,y)=E_x(y,y)=0$ follow from \eqref{E} and the bounded first derivatives. The diagonal value of the second derivative is
\begin{equation}\label{diag}
 E_{xx}(y,y)=8U(y,y)=4[K_q(y,0)+K_p(y,0)] .
\end{equation}
Every other term of \eqref{Exx} tends uniformly to zero as $d\downarrow0$, including the angle-integrated terms. At $y=0$ this value is zero; at $x=0$ both tails themselves vanish since $u=v$, but their $x$ derivatives need not. At the outer edge the required derivatives are one-sided. No collar condition on the potentials enters this lemma.

\subsection{Uniform approximation and weak derivative limit}
Extend $p,q$ boundedly and continuously past the endpoints (constant extensions suffice) and convolve with nonnegative smooth approximate identities. The resulting $p_n,q_n$ converge uniformly on the needed compact intervals and have the same sup cap. The approximants need not arise from a physical metric: this is a lemma about all reduced potentials. Uniform bounds are independent of their derivatives or the approximation rate.

The closed-triangle $C^1$ convergence of $K_{j,n}$, and the sup convergence of the bounded remainders in \eqref{Ru}--\eqref{Rv}, have already been proved. To see why the singular terms introduce no loss in the limit, replace every instance of $q_j'$ in the single and double angle integrals of $E_{xx}$ by \eqref{angle}. After multiplication by $s^2$ or $s^3$ the right sides are $4d$ or $8d^2$ times bounded endpoint evaluations and angle integrals of $q_j$ against fixed weights. In the product case they additionally contain the bounded other-tail factor. Split each product difference into a difference in one factor times bounded remaining factors. Thus the resulting expressions converge uniformly for $d>0$, with uniform bounds vanishing as $d\downarrow0$; they extend by zero on the diagonal. All regular terms in \eqref{Exx} converge uniformly too. It follows that $E_n,(E_n)_x,(E_n)_{xx}$ converge on the closed triangle to $E,E^{(1)},J$ with $J$ continuous and $|J|\le M_*$. In particular the diagonal identities, including \eqref{diag}, pass to the limit.

For fixed $y>0$ and $\phi\in C_c^\infty(0,y)$, the smooth identity
$\int_0^y E_n\phi''=\int_0^y (E_n)_{xx}\phi$ passes to the uniform limit, identifying $J$ as the weak second derivative in $x$. More strongly, for $0\le a\le b\le y$, both fundamental-theorem identities pass to the limit:
\[
 E(y,b)-E(y,a)=\int_a^b E^{(1)}(y,x)\dd x,
 \qquad E^{(1)}(y,b)-E^{(1)}(y,a)=\int_a^b J(y,x)\dd x .
\]
Continuity of both limits proves that $E$ has two continuous $x$ derivatives (one-sided at the endpoints), with $E_x=E^{(1)}$ and $E_{xx}=J$. This also establishes the endpoint traces required for integration by parts without a hidden smoothness premise. At $y=0$ only the continuous corner value is used. The argument is specific to the averaged kernel; it makes no assertion of pure second derivatives of the unaveraged tail for continuous $q$.

Uniform kernel and first-partial convergence likewise imply convergence of the solutions and boundary residuals on the compact causal domains by \eqref{sol} and \eqref{Ftail}; passing to distributions gives the physical wave equation with the continuous potential, and the energy uniqueness argument applies. Equation \eqref{W} passes by bounded convergence over the causal shell triangle, including the terminal time. No common modulus of continuity over the whole potential class is used.

\subsection{Signed primitive identity and Volterra stability}
Put $H=\Ptwo(q-p)$. Then $H''=q-p$, $H(0)=H'(0)=0$. At fixed $y$,
\[
 \int_0^y H''(x)E(y,x)\dd x
 =[H'E-HE_x]_0^y+\int_0^y H(x)J(y,x)\dd x .
\]
The boundary bracket vanishes at $0$ by anchoring and at $y$ by the two diagonal zeros. Hence \eqref{W} becomes the exact nonlinear two-potential equation
\begin{equation}\label{signed}
 D(y)=-2H(y)-\int_0^y H(x)J(y,x)\dd x .
\end{equation}
All scattering orders of both potentials are retained. The norm of $H$ is of a signed primitive and is not an absolute-potential integral. The triangle inequality yields
$\norm D\le(2+M_*L)\norm H$.
Conversely
\[
 |H(y)|\le\tfrac12\norm D+\tfrac12 M_*\int_0^y |H(x)|\dd x .
\]
The integral Gronwall bound gives $\norm H\le\frac12 e^{M_*L/2}\norm D$. Thus Lemma~\ref{lem:primitive} holds with
\begin{equation}\label{constants}
 c_R=2e^{-M_*L/2},\qquad C_R=2+M_*L .
\end{equation}
If $D=0$, then $H=0$ and $H''=q-p=0$ on the shell, including endpoints by continuity. Exact injectivity is not a claim that differentiating noisy data is stable. This concludes the lemma.

\section{Full-prior upper bound}\label{sec:upper}
\subsection{Subtract signed primitives before interpolation}
Let $d$ denote the difference between two worlds compatible with the same observation. Their individual clean traces differ by at most $2\delta$. The exact row identities
\[
 q_M-q_0=\Delta b,\qquad q_J-q_0=2c
\]
cancel the entire common term $r''/r+bV$ as well as the common reference mass contribution, before any interpolation. Lemma~\ref{lem:primitive} gives
\begin{equation}\label{difference}
 \norm{\Ptwo db}\le\frac{4\delta}{c_R\Delta},\qquad
 \norm{\Ptwo dc}\le\frac{2\delta}{c_R}.
\end{equation}
At zero noise the lemma identifies the three potentials exactly; hence $b=(q_M-q_0)/\Delta$, $c=(q_J-q_0)/2$, $A=\sqrt b$, $r=\sqrt{b/c}$, and $V=(q_0-r''/r)/b-\mu_0$ as exact functions. No noisy recovery of $V$ or its derivatives is required.

For $v=db$ or $dc$, the fixed geometric caps and positive lower bounds give $\norm{v''}\le B$ for a fixed constant $B$. Also $v=0$ on both collars. Let $S=\norm{\Ptwo v}$. At $x\in I$, take $s\le\min(l_-,l_+)$; the centered second difference of $\Ptwo v$ divided by $s^2$ equals
\[
 \int_{-s}^s\frac{s-|z|}{s^2}v(x+z)\dd z.
\]
The weight has unit mass, zero first moment and second moment $s^2/6$. Taylor's inequality with bounded continuous second derivative gives
\[
 |v(x)|\le4S/s^2+Bs^2/12 .
\]
Choose $s=S^{1/4}$ for sufficiently small positive $S$ in fixed calibrated units and use the prior cap otherwise. If $S=0$, then $v=(\Ptwo v)''=0$. Thus $\norm v\le C\min(1,\sqrt S)$. Since $\delta\le\Delta_0(\delta/\Delta)$, and the map $(b,c)\mapsto\sqrt{b/c}$ is uniformly Lipschitz on their fixed positive compact rectangle, we obtain
\begin{equation}\label{geometrydiam}
 \norm{db}+\norm{dr}\le C_{\rm geom}\min(1,\sqrt{\delta/\Delta}).
\end{equation}
The bounds apply to arbitrary compatible worlds in the full prior; none requires a common modulus of $r''$, of $A''$, or of $V$.

\subsection{First variation in the zeroth metric jets}
In \eqref{J} set $p=r'$ and
\[
 G(x,b,r,p)=\frac{2w'p}{rb}-\frac{2wp^2}{r^2b}.
\]
For worlds indexed by $0,1$ interpolate linearly in $b,r$:
$b_s=b_0+s\beta$, $r_s=r_0^{\rm world}+s\rho$, with $\beta=b_1-b_0$ and $\rho=r_1-r_0^{\rm world}$. The interpolant need not be admitted or produce the same observations. Its lower bounds and uniform first and second derivative caps follow from convexity of these bounds. Differentiation under the integral and integration by parts give
\begin{align}
 \frac{\dd}{\dd s}\mathcal J_w(b_s,r_s)
 &=\int_0^L(G_b\beta+G_r\rho+G_p\rho')\dd x\notag\\
 &=\int_0^L[G_b\beta+(G_r-\partial_xG_p)\rho]\dd x .
 \label{firstvariation}
\end{align}
Here $G_p=2w'/(rb)-4wp/(r^2b)$ vanishes near both endpoints, so the boundary term is zero. Direct expansion yields
\begin{align}
 G_b&=-\frac{2w'r'}{rb^2}+\frac{2w(r')^2}{r^2b^2},\
 G_r-\partial_xG_p
 &=-\frac{2w''}{rb}+\frac{4w'r'}{r^2b}+\frac{2w'b'}{rb^2}
   +\frac{4wr''}{r^2b}-\frac{4w(r')^2}{r^3b}
   -\frac{4wr'b'}{r^2b^2}.
\end{align}
All quantities on the right are evaluated on the interpolant. No third metric jet occurs. With $m_b=A_{\min}^2$, $m_r=r_{\min}$, $W_j=\norm{w^{(j)}}$, $P$ a cap on $|r'|$, $B_1$ a cap on $|b'|$, and $R_2$ the cap on $|r''|$, use the explicit bounds
\begin{align}
 K_b&=\frac{2W_1P}{m_rm_b^2}+\frac{2W_0P^2}{m_r^2m_b^2},\
 K_r&=\frac{2W_2}{m_rm_b}+\frac{4W_1P}{m_r^2m_b}
 +\frac{2W_1B_1}{m_rm_b^2}+\frac{4W_0R_2}{m_r^2m_b}\notag\\
 &\quad+\frac{4W_0P^2}{m_r^3m_b}+\frac{4W_0PB_1}{m_r^2m_b^2}.
\end{align}
Integrating \eqref{firstvariation} in $s$ proves the key Lipschitz bound
\begin{equation}\label{lip}
 |\mathcal J_w(g_1)-\mathcal J_w(g_0)|
 \le L(K_b\norm\beta+K_r\norm\rho).
\end{equation}
This bound is in the zeroth metric jets, not merely a H\"older bound obtained through $r'$.

For each observation with a nonempty compatibility set, take the midpoint of the infimum and supremum of $\mathcal J_w$ over that set; take zero on empty sets. The scalar range is uniformly bounded by \eqref{J}, and its diameter is bounded using \eqref{geometrydiam} and \eqref{lip}. The loss of the midpoint is at most half the diameter without any need for extremum attainment or compactness of the prior. This gives the asserted upper bound and proves exact recovery at zero noise.

\section{Fixed-width oscillatory lower bound}\label{sec:lower}
\subsection{Exact compact compensation on the physical prior}
Use the reference world $(A,r,V)=(1,r_0,0)$ with $r_0=R+x$. Since $w$ is continuous, nonnegative and nonzero, choose a real nonzero $\chi\in C_c^\infty(I)$ supported inside a fixed open interval where $w>0$. Put $W=\int_0^L w\chi^2\dd x>0$. For $0<h\le1$ in calibrated units and a fixed small positive $\gamma$, define
\begin{equation}\label{compensate}
\begin{gathered}
 f_h(x)=\chi(x)\cos(x/h),\qquad e_h=\gamma h^4 f_h'',\\
 b_h=1+e_h,\qquad A_h=\sqrt{b_h},\qquad r_h=r_0 A_h,\\
 V_h=\frac{\mu_0-r_h''/r_h}{b_h}-\mu_0 .
\end{gathered}
\end{equation}
Here $f_h$ is a spatial test function, not a new boundary drive, and $e_h$ is a metric perturbation, not the observation error. The support width of $\chi$ does not shrink with $h$. For $j=0,1,2$ set
\[
 M_j=\sum_{k=0}^{j+2}\binom{j+2}{k}\norm{\chi^{(k)}}.
\]
Leibniz gives $\norm{e_h^{(j)}}\le\gamma M_j h^{2-j}$. Choose $\gamma\le1$ and $\gamma M_0\le1/2$ so $1/2\le b_h\le3/2$. Then
\[
 \norm{A_h-1}\le\gamma M_0,\qquad
 \norm{A_h'}\le\gamma M_1/\sqrt2,\qquad
 \norm{A_h''}\le\gamma(M_2+M_1^2)/\sqrt2 .
\]
Indeed $A_h'=b_h'/(2A_h)$ and $A_h''=b_h''/(2A_h)-(b_h')^2/(4A_h^3)$. Product differentiation of $r_h-r_0=r_0(A_h-1)$ bounds the combined $C^2$ deviation by $C_g\gamma$, where one may use (with the sum-of-suprema $C^2$ norm)
\[
 C_g=(1+R+L)\left(M_0+\frac{M_1}{\sqrt2}
              +\frac{M_2+M_1^2}{\sqrt2}\right)+M_0+\sqrt2 M_1 .
\]
Also
\[
 r_h''/r_h=A_h''/A_h+2A_h'/(r_0 A_h),
 \qquad C_d=M_2+M_1^2+2M_1/R
\]
gives $\norm{r_h''/r_h}\le C_d\gamma$. The compensator satisfies
$\norm{V_h}\le2\gamma(\mu_0M_0+C_d)$. Decrease $\gamma$ once to ensure
\[
 C_g\gamma\le\rho_g,\qquad
 2\gamma(\mu_0M_0+C_d)\le\min(\rho_V,\mu_0/2).
\]
A strictly positive $\gamma$ works independently of $h,\delta,\Delta$.
All geometry and nuisance coincide with the reference outside the compact patch; both collars, the prior caps, and both physical effective mass signs are preserved. The nuisance is smooth for each $h$, but its derivatives need not obey a common bound. It is one common physical potential for all three rows, not a separately fitted potential for each probe.

The compensation is exact:
\[
 c_h=r_0^{-2},\quad
 q_{0,h}=q_{0,*}=\mu_0,\quad
 q_{J,h}=q_{J,*}=\mu_0+2r_0^{-2},\quad
 q_{M,h}-q_{M,*}=\Delta e_h .
\]
The first and angular traces agree identically, since the calibration is unchanged. The signed double primitive of the last difference is precisely $\Delta\gamma h^4 f_h$, including its anchors at zero, as $f_h$ and $f_h'$ vanish there. By Lemma~\ref{lem:primitive},
\begin{equation}\label{datadistance}
 \max_i\norm{F(q_{i,h})-F(q_{i,*})}
 \le C_1\Delta h^4,\qquad C_1=C_R\gamma\norm\chi>0 .
\end{equation}
This covers the entire recording interval and all scattering orders. The vanishing signed primitive beyond the patch does not imply a vanishing physical late-time tail.

\subsection{Quadratic averaged separation and exact leading coefficient}
Let $u=\log A_h$. Then $r_h'/b_h=e^{-u}(1+r_0u')$ and
$(r_h'/b_h)'=r_0e^{-u}(u''-(u')^2)$. Equation~\eqref{ric} becomes
\[
 \operatorname{Ric}_{g_h}(k_h,k_h)=-2b_h^{-2}(u''-(u')^2),\quad
 b_h\operatorname{Ric}_{g_h}(k_h,k_h)=(b_h^{-1})''-2b_h^{-1}(u')^2.
\]
The first is a pointwise contraction; the second is its affine density. Flat space has zero Ricci tensor. Integrating twice against the compact weight, using $\int w''=0$ and $u'=e_h'/(2b_h)$, yields the exact signed identity
\begin{equation}\label{conformal}
 \mathcal J_w(g_h)=
 \underbrace{\int_0^L w''(b_h^{-1}-1)\dd x}_{L_h}
 -\frac12\int_0^L w\frac{(e_h')^2}{(1+e_h)^3}\dd x .
\end{equation}
The quadratic term is negative. Using $(1+e)^{-1}-1=-e+e^2/(1+e)$ and integrating the linear part twice by parts,
\[
 |L_h|\le C_Lh^4,\qquad
 C_L=\gamma\|w^{(4)}\chi\|_1+2\gamma^2 M_0^2\|w''\|_1 .
\]
In particular $-\int w'' e_h=-\gamma h^4\int w^{(4)}f_h$ exactly. The pointwise $O(h^2)$ bound on $e_h$ alone would not suffice.

The exact derivative is
\[
 e_h'=\gamma h[\chi\sin(x/h)-3h\chi'\cos(x/h)
       -3h^2\chi''\sin(x/h)+h^3\chi'''\cos(x/h)].
\]
The bracket differs from $\chi\sin(x/h)$ by at most $Kh$, where
$K=3\norm{\chi'}+3\norm{\chi''}+\norm{\chi'''}$. Put
$D_w=\|(w\chi^2)'\|_1$. A single integration by parts gives
\[
 \left|\int_0^L w\chi^2\sin^2(x/h)\dd x-W/2\right|
 \le hD_w/4 .
\]
As $w\ge0$, the squared remainder is nonnegative; the cross error is bounded by $2hK\|w\chi\|_1$. Choose a fixed $0<h_0\le1$ satisfying
\[
 h_0(D_w/4+2K\|w\chi\|_1)\le W/4,
 \qquad C_L h_0^2\le\gamma^2W/54 .
\]
A zero coefficient imposes no restriction. For every $0<h\le h_0$,
$\int w(e_h')^2\dd x\ge\gamma^2h^2W/4$, hence the second integral in \eqref{conformal}, with its factor $1/2$, is at least $\gamma^2Wh^2/27$ in magnitude because $b_h^3\le27/8$. Therefore
\begin{equation}\label{separation}
 \mathcal J_w(g_h)\le-\gamma^2Wh^2/54.
\end{equation}
No phase subsequence has been selected. Moreover the bracket-square integral is $W/2+O(h)$ by the same averaging and both cross and squared-remainder bounds, while $b_h^{-3}=1+O(h^2)$ uniformly. With $\gamma,w,\chi$ fixed,
\begin{equation}\label{coefficient}
 \mathcal J_w(g_h)=-\frac{\gamma^2W}{4}h^2+O(h^3).
\end{equation}
The coefficient is exact for the constructed family, not the sharp minimax prefactor. It comes from the nonlinear fixed-width averaged effect, rather than a localized shrinking bump with a potentially vanishing weighted response.

\subsection{Exact midpoint argument and saturation}
For $\delta>0$ choose $h=\min(h_0,(2\delta/(C_1\Delta))^{1/4})$. By \eqref{datadistance} the midpoint of the two clean three-record vectors is compatible with both worlds, each per-channel error bounded by $\delta$. At that common observation any deterministic scalar estimator has error at least half the target separation in one world. Equation~\eqref{separation} yields
\[
 \mathcal R_w(\delta,\Delta)\ge
 \frac{\gamma^2W}{108}\min\left(h_0^2,\sqrt{2/C_1}\sqrt{\delta/\Delta}\right).
\]
Thus one may take $a_w=(\gamma^2W/108)\min(h_0^2,\sqrt{2/C_1})$ in \eqref{risk}. The fixed perturbation at $h=h_0$ establishes saturation at large relative noise without increasing the amplitude parameter. At $\delta=0$ the lower bound is trivial; the upper proves exact recovery. All joint paths of $\Delta$ and $\delta$ are covered.

\section{Pointwise contrast on the same prior}\label{sec:point}
Fix any $x_*\in I$. Choose $\chi_{\rm loc}\in C_c^\infty(-1,1)$ identically one near zero, and $\psi(s)=s^4\chi_{\rm loc}(s)/24$. In the same conformal family and with the same formula \eqref{compensate} for $V_h$, now take
\[
 e_h=\gamma h^2\psi''((x-x_*)/h).
\]
Restrict $h\le1$ below the clearance of $x_*$ from the collars. The bounds
\[\norm{e_h^{(j)}}\le\gamma h^{2-j}\norm{\psi^{(j+2)}},\qquad j=0,1,2,\]
allow exactly the preceding admissibility proof with $M_j$ replaced by these derivative norms and with a new fixed positive $\gamma$. In particular all prior and nuisance constraints hold. At the center $b_h=1$, $b_h'=0$, $b_h''=\gamma$; $u'=0$, $u''=\gamma/2$. The pointwise contraction in Section~\ref{sec:lower} is exactly $-\gamma$, whereas it is zero in the reference world. The affine normalization and the metric values at the designated sphere agree in the two worlds.

The two compensated channels still coincide; the anchored double primitive in the remaining channel is $\Delta\gamma h^4\psi((x-x_*)/h)$. Thus the complete trace distance is at most $C_R\gamma\norm\psi\Delta h^4$. For every positive noise level choose $h>0$ within clearance with this distance at most $2\delta$. Their midpoint forces a pointwise error at least $\gamma/2$ independently of the noise and gap. A finite upper bound follows directly from \eqref{ric} using the two-jet caps and positive lower bounds (the zero estimator suffices). Exact data recover the true $C^2$ metric as functions and hence the pointwise contraction. This completes Theorem~\ref{main}.

\section{Relation to existing work and scope}
The geometric identity underlying \eqref{J} is classical: Raychaudhuri and Sachs describe congruence evolution \cite{raychaudhuri,sachs}, and the null equation with expansion, shear and twist is stated explicitly in \cite[Sec.~2.4.4]{poisson}. The warped Ricci formula \cite{dobarro} independently yields the same contraction. We claim no novelty for these identities or for their spherical specialization.

The inverse component is in a different data setting from half-line boundary control \cite{mikhaylov}, which provides context for the causal response but not the specific rough-potential signed-primitive bound proved here. Fixed-energy Dirac partial-wave inverse scattering in restricted black-hole families \cite{daude2010} uses different physical probes and data. Lorentzian reconstruction from light observation sets and nonlinear wave interactions \cite{kurlassov} addresses causal and conformal geometry under other assumptions. Conformal counterexamples for partial wave data \cite{liimatainen} likewise concern a different inverse setting. Our pair uses a shared ordinary scalar nuisance within each world and exactly preserves two actual scalar channels; only the physical mass contrast remains. These are bounded comparisons, not an exhaustive priority search.

The companion QCSR-C Rev3 work \cite{rev3} supplies the nonlinear continuous-record lemma and the underlying geometry and scalar-curvature model. The present paper reproduces the continuous lemma rather than treating a Born estimate as nonlinear control. Its distinct results are the Lipschitz variation \eqref{lip} for the new physical functional and the compensated fixed-patch quadratic separation \eqref{coefficient}, which together certify the sharp minimax order. The previous pointwise geometric lower construction is adapted only to contrast the very same null component. QCSR-C05 is a separate paper and does not supersede QCSR-C Rev3.

The integral is signed even though the weight is nonnegative. A fixed numerical affine-coordinate weight would define a different functional since $\lambda(x)-\lambda(0)=\int_0^x b(s)\dd s$. We make no assertion about that alternative or weights shrinking with noise. No Einstein equations, stress tensor, energy condition, full ANEC, null completeness, or caustic conclusion is used or obtained. The model concerns three continuous records, not predetermined tags or a discretization theorem, nor any particular apparatus. The sharpness is up to fixed multiplicative constants, not an exact optimal constant.

\paragraph{Reproducibility.}
The two companion exact symbolic scripts verify the affine normalization, geometric and compensation identities, first variation, oscillatory derivative and localized jets; the independent script computes the four-dimensional Ricci tensor from the diagonal metric. Neither script proves the analytic uniform estimates, support, slack or minimax steps. Those are established above. The reproducibility archive includes the TeX, bibliography, exact unmodified scripts, manifest and rerun instructions.

\section*{AI assistance disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.
\bibliographystyle{plain}
\bibliography{QCSR_C05_Rev1}
\end{document}